\documentclass{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,booktabs,microtype,needspace,tikz}
\usepackage[hidelinks,pdfauthor={Damian Reda},
  pdftitle={Normality from the first two occurrences of binary words}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\theoremstyle{definition}
\newtheorem*{definition}{Definition}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F_2}

\newcommand{\asc}{\operatorname{asc}}
\newcommand{\A}{\mathcal A}
\newcommand{\M}{\mathcal M}
\newcommand{\ssec}[1]{\textsection\ref{#1}}
\newcommand{\oeis}[1]{\href{https://oeis.org/#1}{#1}}
\newcommand{\w}[1]{\mathtt{#1}}
\title[Normality from the first two occurrences]{Normality from the first two occurrences\\ of binary words}
\author[]{Damian Reda}
\date{29 December 2026}

\begin{document}
\begin{abstract}
An infinite binary sequence is normal if every word of length $n$ occurs in it with limiting frequency $2^{-n}$. We prove that a sequence is normal whenever, for all but finitely many words $w$, the first two occurrences of $w$ are followed by different letters. Later occurrences are not restricted. The Ehrenfeucht--Mycielski sequence has this property, so it is normal. This proves the balance conjecture and its extension by Sutner to all words and all finite seeds. The theorem also applies to the greedy sequence A330731, which was conjectured to be normal, and to A334941, for which it was asked whether every word occurs. The latter is the lexicographically least sequence with the property. Uncountably many sequences have the property for all words, yet they have only $2^{O(N/\log N)}$ prefixes of length $N$. All theorems have been verified in Lean.
\end{abstract}
\maketitle

\section{Two occurrences are enough}\label{intro}
Let $b=b_0b_1b_2\ldots$ be a sequence with letters in $\{0,1\}$. A word $w$ of length $n$ \emph{occurs} at position $i$ if $b_i\ldots b_{i+n-1}=w$, and then $b_{i+n}$ is the letter that \emph{follows} this occurrence. The sequence is \emph{normal} if for every $n$ and every word $w$ of length $n$ the proportion of positions $i<N$ at which $w$ occurs tends to $2^{-n}$ as $N\to\infty$.

We say that $b$ has the \emph{first-two property} at $w$ if either $w$ occurs at most once or its first two occurrences are followed by different letters. The empty word occurs at every position, so at the empty word the property says $b_0\ne b_1$.

\begin{theorem}[Criterion]\label{main}
If a binary sequence has the first-two property at all but finitely many words, then it is normal.
\end{theorem}

The hypothesis is silent about the third and all later occurrences of a word, although these make up almost all of the sequence for short words. It acts through long words, whose first two occurrences are for a long time the only ones.

\subsection*{Sequences that contradict a single precedent}
A \emph{rule} is a map $f$ from finite words to $\{0,1\}$. Starting from a finite word $s$, the \emph{seed}, it generates the sequence that begins with $s$ and continues with $b_t=f(b_0\ldots b_{t-1})$. If $v$ is a suffix of $u=u_0\ldots u_{t-1}$, a \emph{precedent} of $v$ in $u$ is an index $e<t$ such that $v$ is also a suffix of $u_0\ldots u_{e-1}$. So $v$ has occurred before, and $u_e$ is the letter that followed it. We call a rule \emph{contrary} if for every $u$ and every suffix $v$ of $u$ with exactly one precedent $e$ it satisfies $f(u)\ne u_e$.

\begin{theorem}[Contrary rules]\label{rules}
A contrary rule generates a normal sequence from every finite seed.
\end{theorem}
\begin{proof}
Suppose that the first two occurrences of $w$, at positions $i<j$, are followed by the same letter, and put $t=j+|w|$. If $t\ge|s|$, then in $u=b_0\ldots b_{t-1}$ the suffix $w$ has exactly one precedent, namely $i+|w|$. Hence $b_t\ne b_{i+|w|}$, a contradiction. So $t<|s|$ and in particular $|w|<|s|$. There are finitely many such words, and Theorem~\ref{main} applies.
\end{proof}

The following three rules are in the literature.
\begin{itemize}
\item \emph{Ehrenfeucht--Mycielski} \cite{EM}, \oeis{A038219}. Take the longest suffix that has a precedent. Append the opposite of the letter at its last precedent. For the empty word append $1$.
\item \emph{Pourkavoos}, \oeis{A330731}. Take the longest suffix that has been followed by $0$ and by $1$ a different number of times. Append the letter that has followed it less often. If there is no such suffix, append $0$.
\item \emph{Sigrist}, \oeis{A334941}. Append the letter that completes the shortest word that has not yet occurred. If both letters do so with the same length, append $0$.
\end{itemize}
The Ehrenfeucht--Mycielski sequence $\w{0100110101110001}\ldots$ has the seed $\w0$. The other two sequences have the empty seed. They begin $\w{0100110111000101}\ldots$ and $\w{0100011010111001}\ldots$.

\begin{corollary}\label{three}
These three rules are contrary. From every finite seed each of them generates a normal sequence.
\end{corollary}
\begin{proof}
Let the suffix $v$ of $u$ have exactly one precedent $e$, and let $c=u_e$. If a longer suffix has a precedent, this is also a precedent of $v$, so it is $e$.

The longest suffix that has a precedent is at least as long as $v$. Its last precedent is $e$, and the first rule appends the opposite of $c$. For the second rule, $v$ has been followed once by $c$ and never by the other letter. The longest suffix with unequal counts is at least as long, its only precedent is $e$, and the rarer letter is the opposite of $c$. For the third rule, $vc$ has occurred and so has $v'c$ for every suffix $v'$ of $v$. With $\bar c\ne c$ the word $v\bar c$ has not occurred. So the shortest new word is at most as long as $v\bar c$, and it ends with $\bar c$.
\end{proof}

In particular the proportion of ones in the Ehrenfeucht--Mycielski sequence tends to $1/2$. This is the \emph{balance conjecture}, which goes back to \cite{EM}. Normality of the sequence \oeis{A330731} was conjectured in its entry. The entry of \oeis{A334941} asks whether every finite word occurs. By Corollary~\ref{three} every word occurs with the expected frequency.

\subsection*{How many sequences have the property}
At some times the first-two property determines the next letter and at others it leaves a choice. In $\w{010011}$ the last letter has the precedents $2$ and $5$, which are followed by $0$ and by $1$. No longer suffix has a precedent, and both $\w{0100110}$ and $\w{0100111}$ can be continued to sequences with the property. We show in \ssec{choices} that there are infinitely many free choices, but few of them.

\begin{theorem}[All sequences with the property]\label{many}
Let $\mathcal F$ be the set of binary sequences that have the first-two property at all words, including the empty word.
\begin{enumerate}
\item[(i)] The set $\mathcal F$ is uncountable.
\item[(ii)] There is a constant $C$ such that for all $N\ge2$ the sequences in $\mathcal F$ have at most $2^{CN/\log N}$ different prefixes of length $N$.
\item[(iii)] The sequence \oeis{A334941} is the least element of $\mathcal F$ in the lexicographic order.
\end{enumerate}
\end{theorem}

So a family with $2^{o(N)}$ prefixes consists entirely of sequences in which, for each fixed $n$, all $2^n$ words of length $n$ are equally frequent.

\subsection*{Earlier work}
Ehrenfeucht and Mycielski \cite{EM} proved that every word occurs infinitely often in their sequence and asked for the density of ones. McConnell \cite{McC} showed that the lower density is positive. Sutner \cite{S03} placed all limit points of the density in $[0.11,0.89]$, and Kieffer and Szpankowski \cite{KS} in $[\frac14,\frac34]$. Krishna and Nandakumar \cite{KN} study words of length two. Herman and Soltys \cite{HS} compute the next letter in a constant number of operations. The balance conjecture is listed as open in \cite[Open question~2]{Pe} and \cite[p.~11]{BSH}.

That the Ehrenfeucht--Mycielski sequence has the first-two property is known. It is Sutner's alternation principle \cite[Proposition~1]{S03}, and it is stated in \cite[\S2]{KS}. We have not found the property studied as a hypothesis for general sequences, or a proof that it implies normality.

Sutner proves balance under the assumption that the match length, the length of the longest suffix with a precedent, never falls more than a fixed amount below an earlier value \cite[Theorem~2]{S03}. An archived manuscript \cite{S07} states normality as a theorem and derives it from the claim that the drop is at most $2$. The proof of that claim appeals to a lemma that we could not identify, because the reference is printed as ``lemma~??''. Later slides \cite[slides 65 and 67]{S12} list the bounded drop, balance, normality, and normality for arbitrary seeds as conjectures. Corollary~\ref{three} proves the last three. We do not use the bounded drop and do not prove it.

Kamae and Xue \cite{KX} give a criterion for normality in terms of the total number of pairs of equal blocks and apply it to a sequence that keeps this number small at each step, \oeis{A402171}. That rule adds contributions of all suffixes and is not contrary. After $\w{0100110111000101000}$ the suffix $\w{1000}$ has one precedent, followed by $1$, and the rule appends $1$. Avoiding repetition does not by itself lead to normality. The Linus sequence avoids long repeated blocks at the end, and the limits of its word frequencies have zero entropy \cite{BKS}.

\subsection*{Outline of the proof}
We follow the longest suffix that has occurred before and show that it is a new label at almost every step. A label is a word $xv$ whose last part $v$ has a fixed length $n$. If there are few possible $x$, no $v$ can be frequent. The first-two property gives a rule for predicting the letter after a word, and the errors of these predictions form polynomials over $\F$ on which the sequence acts by multiplication with $1+X$. A combinatorial lemma about such polynomials shows that a typical $x$ has at least $2^{(1-\varepsilon)n}$ extensions by at most $n+1$ letters that occur before time $N$. Since a prefix of length $N$ has room for few such $x$, every $v$ occurs with upper frequency at most $2^{-(1-2\varepsilon)n}$. A classical criterion then gives normality.

\begin{center}
\smallskip
\begin{tabular}{@{}lll@{}}
\toprule
Section & Tool & Outcome\\
\midrule
\ssec{trails} & closed trails in de Bruijn graphs & the match length rises $o(N)$ times\\
\ssec{clean} & first followers & a difference identity over $\F$\\
\ssec{slides} & error polynomials & projections $C\mapsto (C+(1+X)^h)/X$\\
\ssec{coding} & digits in base $s$ & $2^{(1-\varepsilon)D}$ polynomials\\
\ssec{tree} & branching words & few regular words\\
\ssec{conclusion} & Piatetski-Shapiro's criterion & normality\\
\bottomrule
\end{tabular}
\smallskip
\end{center}

\section{Closed trails}\label{trails}
Fix a binary sequence $b$ and an integer $m\ge0$ such that $b$ has the first-two property at all words of length at least $m$. Under the hypothesis of Theorem~\ref{main} such an $m$ exists. The notation $o(N)$ refers to $N\to\infty$ with $b$ and $m$ fixed.

We speak of \emph{times} instead of positions. For $0\le k\le t$ let
\[
 w_k(t)=b_{t-k}\ldots b_{t-1}
\]
be the \emph{window} of length $k$ at time $t$. It is followed by $b_t$. A word occurs \emph{at time} $t$ if it is a window at $t$. We call $w_k(t)$ \emph{old} if $w_k(t)=w_k(i)$ for some $i$ with $k\le i<t$, and \emph{new} otherwise. The \emph{match length} $L(t)$ is the greatest $k$ for which $w_k(t)$ is old, and $L(0)=0$. For $t\ge1$ the window $w_k(t)$ is old exactly when $k\le L(t)$. Since $w_{k+1}(t+1)=w_k(t)\,b_t$, we have
\begin{equation}\label{up}
 L(t+1)\le L(t)+1 .
\end{equation}

The \emph{de Bruijn graph} of order $k$ has the words of length $k$ as vertices. Each word of length $k+1$ is an edge from its first $k$ letters to its last $k$ letters. At time $t\ge k$ the sequence takes a step from $w_k(t)$ to $w_k(t+1)$ along the edge $w_{k+1}(t+1)$. Step $t$ is \emph{new of order $k$} if this edge has not been used before, that is, if $L(t+1)\le k$. Otherwise it is \emph{old of order $k$}.

\begin{lemma}[Closed trails]\label{closed}
Let $k\ge m$ and $k\le s\le t$. Suppose that the steps $s,\ldots,t-1$ are new of order $k$ and that step $t$ is old. Suppose also that $s=k$ or that step $s-1$ is old. Then $w_k(s)=w_k(t)$.
\end{lemma}
\begin{proof}
We first show that if step $t'$ is old, then among the edges used before time $t'$ every vertex $v$ has as many incoming as outgoing edges. Suppose that the sequence is at $v$ at a time $u\le t'$ and step $u$ is old. Then $u$ is not the time of the first visit to $v$. It is not the time of the second visit either, since the first two visits are followed by different letters. So both edges out of $v$ have been used before $t'$, and at most two edges enter $v$. Now suppose that all steps from $v$ at times $u\le t'$ are new. Then $v\ne w_k(t')$. An edge into $v$ that is first used at step $i<t'$ leads to $v$ at time $i+1<t'$ and is followed by a new edge out of $v$. In both cases $v$ has at least as many outgoing as incoming edges. The two totals are equal, so equality holds at every vertex.

The graph is therefore balanced at time $t$. It is also balanced at time $s$, because step $s-1$ adds no edge if it is old and because no edge has been used if $s=k$. Between $s$ and $t$ the new edges form a trail from $w_k(s)$ to $w_k(t)$. Adding this trail preserves balance only if its ends agree.
\end{proof}

\begin{lemma}[Growth of match lengths]\label{growth}
If $L(t)\ge2m+1+j$ with $j\ge0$, then $j^2\le4t$. Hence $K(N)=\max_{t\le N}L(t)$ satisfies $K(N)\le2\sqrt N+2m+1$.
\end{lemma}
\begin{proof}
Let $T_k$ be the least $t$ with $L(t)\ge k$, if there is one. For $k\ge m$ the step $T_{k+1}-1$ is the first old step of order $k$. By Lemma~\ref{closed} with $s=k$, the window $w_k(T_{k+1}-1)$ is the prefix of $b$ of length $k$.

Let $k\ge2m+1$ and put $p=T_{k+1}-T_k-1$. The vertex $w_k(T_{k+1}-1)$ is left along an old edge at time $T_{k+1}-1$, so it has been visited at least twice before. At the second visit it is an old window of length $k$. Hence $T_k\le T_{k+1}-2$ and $p\ge1$. The prefix of length $k-1$ is a window at $T_k-1$, where it starts at position $T_k-k$. The prefix of length $k$ is a window at $T_{k+1}-1$, where it starts at position $T_k-k+p$. Comparing the two, we see that the prefix of length $k-1$ has period $p$.

There is a multiple $q\ge1$ of $p$ with $m\le q\le m+p$. The prefix of length $k-1$ also has period $q$. We claim that $k-1\le2q$. Otherwise the word $x=b_0\ldots b_{q-1}$ occurs at time $q$ and at time $2q$. Let $r\le2q$ be the time of its second occurrence. The first-two property at $x$ gives $b_r\ne b_q$. But $b_q=b_0$ by periodicity, $b_r=b_{r-q}$ since $r<k-1$, and $b_{r-q}=b_0$ is the first letter of $x$. This is a contradiction. So $k-1\le2(p+m)$. For $k=2m+1+i$ this gives $T_{k+1}-T_k\ge i/2+1$. Summing over $i<j$ we obtain $T_{2m+1+j}\ge j^2/4$.
\end{proof}

An \emph{ascent} is a time $t$ with $L(t+1)=L(t)+1$. Let $\asc(N)$ be the number of ascents $t<N$. By \eqref{up}, and since $L(0)=0$ and $L\ge0$,
\begin{equation}\label{variation}
 \sum_{t<N}|L(t+1)-L(t)|\le2\asc(N).
\end{equation}
For every $c\ge0$ there are at most $c+1+2^{c+1}$ times with $L(t)\le c$, because for $t>c$ the window $w_{c+1}(t)$ is then new and so differs from its values at the other such times. In particular $L(t)\to\infty$.

\begin{lemma}[Ascents are rare]\label{ascents}
For all $N,R\ge1$,
\begin{equation}\label{ascbound}
 \asc(N)\le \frac NR+8R\,2^R\,(K(N)+1)+m+1+2^{m+1}.
\end{equation}
Hence $\asc(N)=o(N)$.
\end{lemma}
\begin{proof}
At most $m+1+2^{m+1}$ ascents have $L(t)\le m$. Let $t$ be an ascent with $k=L(t)>m$. Step $t$ is old of order $k$, and step $t-1$ is new of order $k$ because $L(t)\le k$. Let $s<t$ be the start of the longest run of new steps of order $k$ that ends with step $t-1$. By Lemma~\ref{closed} we have $w_k(s)=w_k(t)$. Let $c\ge1$ be the number of \emph{marked} times, which are the $i$ with $s\le i<t$ and $L(i+1)=k$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.15cm,y=1cm,font=\small,>=stealth]
 \foreach \x/\n in {0/s,1.6/,3.2/,4.8/,6.4/t}{\fill (\x,0) circle (1.7pt);}
 \foreach \x in {0,1.6,3.2,4.8}{\draw[->,thick,dashed] (\x+.1,0)--(\x+1.5,0);}
 \foreach \x in {0,1.6,4.8,6.4}{\draw[->] (\x-.06,.08) .. controls (\x-.75,1.15) and (\x+.75,1.15) .. (\x+.06,.08);}
 \node[below=3pt] at (0,0) {$w_{k-1}(s)$};
 \node[below=3pt] at (6.4,0) {$w_{k-1}(t)$};
 \node[below=3pt,font=\footnotesize] at (3.2,0) {$c$ old steps (dashed)};
 \node[font=\footnotesize] at (3.2,1.3) {closed trails of new steps (loops)};
\end{tikzpicture}
\caption{The run that ends at an ascent, seen at order $k-1$. Deleting the closed trails leaves $c$ steps.}\label{run}
\end{figure}

Suppose first that $s>k$. At order $k-1\ge m$ a step $i$ of the run is old exactly at the marked times. Step $s-1$ and step $t$ are old of order $k$, hence of order $k-1$. So the walk of order $k-1$ from $s$ to $t$ consists of $c$ old steps and of runs of new steps, each bounded by old steps (Figure~\ref{run}). By Lemma~\ref{closed} these runs are closed. Deleting them leaves a walk with $c$ steps from $w_{k-1}(s)$ to $w_{k-1}(t)$. After $c$ steps a window has moved by $c$ letters. Since the two windows are equal, $w_{k-1}(s)$ has period $c$.

If $c\ge R$, we count marked times. No time $i$ is marked for two ascents $t'<t$. Otherwise $L(t')=L(i+1)=L(t)=k$ and $s\le i<t'<t$, so step $t'$ would be new of order $k$. So there are at most $N/R$ such ascents.

If $c<R$, then $t$ is determined by $k\le K(N)$, by whether $s=k$, by the letters $b_{s-k}$ and $b_s$, by $c$, and by the first $R$ letters of $w_{k-1}(s)$, or all of them if $k-1<R$. Indeed, if $s=k$ then $w_k(s)$ is a prefix of $b$, and otherwise the period $c$ determines $w_{k-1}(s)$. In both cases we know the edge $w_k(s)\,b_s$. It is new at step $s$, which determines $s$, and the run that starts at $s$ determines $t$. So there are at most $8R\,2^R(K(N)+1)$ such ascents. This proves \eqref{ascbound}. By Lemma~\ref{growth} the last assertion follows on dividing by $N$ and letting first $N$ and then $R$ tend to infinity.
\end{proof}

If the first-two property holds at all words, then $m=0$. Taking $R=\lfloor\frac14\log_2N\rfloor+1$ in \eqref{ascbound} we obtain
\begin{equation}\label{asclog}
 \asc(N)\le C'\,N/\log N\qquad(N\ge2)
\end{equation}
with an absolute constant $C'$, since the second term is $O(N^{3/4}\log N)$.

\section{The first follower of a word}\label{clean}
If a word $w$ occurs in $b$, let $\tau(w)$ be the time of its first occurrence and let $\varphi(w)=b_{\tau(w)}$ be its \emph{first follower}. Fix $N$. We say that $w$ is \emph{seen} if $\tau(w)\le N$.

\begin{definition}
A seen word $w$ of length $k$ is \emph{clean} if
\begin{enumerate}
\item[(C1)] $k<\tau(w)<N$,
\item[(C2)] the windows of length $k$ at the times $\tau(w)-1$ and $\tau(w)+1$ are new, and
\item[(C3)] if $w$ occurs a second time before $N$, its first two occurrences are preceded by different letters.
\end{enumerate}
\end{definition}

Words that violate (C3) are called irregular in \cite{S03} and not good in \cite{KS}. The first-two property concerns the letters after the first two occurrences, and (C3) concerns the letters before them.

\begin{lemma}\label{unclean}
Let $M\ge0$. At most $2(M+1)+6\asc(N)$ seen words $w$ with $\max(m,1)\le|w|\le M$ are not clean.
\end{lemma}
\begin{proof}
We say that the level $k\ge1$ is \emph{crossed} at time $t<N$ if $k$ is greater than one of $L(t)$, $L(t+1)$ and at most the other. By \eqref{variation} there are at most $2\asc(N)$ pairs $(t,k)$ such that $k$ is crossed at $t$. We show that a word $w$ of length $k$ that is not clean is one of the words
\[
 w_k(k),\quad w_k(N)\quad(k\le M),\qquad w_k(t),\quad w_k(t+1),\quad w_{k-1}(t)\quad(k\text{ crossed at }t).
\]
Let $\tau=\tau(w)$. If (C1) fails, then $w=w_k(k)$ or $w=w_k(N)$. Otherwise note that $L(\tau)<k$. If the window of length $k$ at $\tau-1$ is old, then $k$ is crossed at $\tau-1$ and $w=w_k(\tau)$. If the one at $\tau+1$ is old, then $k$ is crossed at $\tau$. If (C3) fails, let $j<N$ be the time of the second occurrence. Then $w_{k+1}(j)$ is old, so $L(j)\ge k+1$. By the first-two property $b_j$ differs from the only earlier follower of $w$, so $L(j+1)\le k$. Thus $k+1$ is crossed at $j$ and $w=w_k(j)$.
\end{proof}

With Lemmas~\ref{growth} and~\ref{ascents} this shows that $o(N)$ of the words that occur twice before $N$ violate (C3). For the Ehrenfeucht--Mycielski sequence this is a statement of Kieffer and Szpankowski \cite[Proposition~3.1]{KS}, who defer its proof. Krishna and Nandakumar report that they could not prove it \cite[\S3.1.5]{KN}.

\begin{lemma}\label{neighbours}
Let $w$ be clean.
\begin{enumerate}
\item[(a)] The word $w\,\varphi(w)$ is seen.
\item[(b)] If $w=zc$ with a letter $c$, there is a letter $a$ such that $azc$ is seen and $\varphi(az)=c$.
\end{enumerate}
\end{lemma}
\begin{proof}
Part (a) holds because $\tau(w)<N$. For (b) let $a$ be the letter before the first occurrence of $w$, which exists by (C1). The word $az$ is the window of length $|w|$ at time $\tau(w)-1$. By (C2) it is new there, so this is its first occurrence, and it is followed by $c$.
\end{proof}

\begin{lemma}[Difference identity]\label{identity}
Let $z$ be a word with $|z|+1\ge m$ and let $a,c$ be letters. If $azc$ is seen and both $az$ and $zc$ are clean, then
\begin{equation}\label{diff}
 \varphi(azc)=\varphi(zc)+\varphi(az)+c\qquad\text{in }\F.
\end{equation}
\end{lemma}
\begin{proof}
Let $k=|z|+1$ and $\tau(azc)=t+1$. Then $b_t=c$, the word $az$ occurs at $t$ and $zc$ occurs at $t+1$. We show that the equations $\varphi(azc)=\varphi(zc)$ and $\varphi(az)=c$ are both true or both false.

Suppose that $\tau(zc)=t+1$. The first equation is clear. By (C2) for $zc$ the window $az$ at time $t$ is new, so $\tau(az)=t$ and $\varphi(az)=b_t=c$.

Suppose that $\tau(zc)\le t$. If $\varphi(az)=c$, then $azc$ occurs at $\tau(az)+1$, so $\tau(az)=t$. By (C2) for $az$ the window $zc$ at time $t+1$ is new, a contradiction. So the second equation is false. For the first, let $\sigma=\tau(zc)$ and let $\sigma'\le t+1$ be the time of the second occurrence of $zc$. If $\sigma'=t+1$, the first-two property at $zc$ gives $\varphi(azc)=b_{t+1}\ne b_\sigma=\varphi(zc)$. If $\sigma'\le t$, then neither of the occurrences at $\sigma,\sigma'$ is preceded by $a$, because $azc$ first occurs at $t+1$. So both are preceded by the other letter, contrary to (C3).
\end{proof}

\section{Sliding along the predictions}\label{slides}
Fix $D\ge1$. We call a word $x$ with $|x|\ge\max(m,1)$ \emph{regular} if, whenever $w$ is a seen word that contains $x$ and $|w|\le|x|+D$, all factors of $w$ of length at least $|x|$ are clean. In this section $x$ is regular, and \emph{admissible} words are seen words $w$ that contain $x$ and satisfy $|w|\le|x|+D$.

We predict each letter by the first follower of the word before it and record the errors, the most recent one first. If two words differ by one step of the sequence, the identity \eqref{diff} relates their errors. In terms of polynomials the step is a multiplication by $1+X$. We use this to produce many extensions of $x$ from a single one. Let $w$ be a word that occurs in $b$ and $0\le d\le|w|$. For $0\le i<d$ delete the last $i$ letters of $w$ and write the result as $zc$ with a letter $c$. Put
\[
 \varepsilon_i(w)=c+\varphi(z),\qquad C_d(w)=\sum_{i<d}\varepsilon_i(w)X^i\in\F[X].
\]
If $|v|=d$, the polynomial $C_d(xv)$ and the word $x$ determine $v$, since one can recover the letters of $v$ from left to right.

The \emph{right slide} of a word $w=az$, where $a$ is a letter, is the word $z\,\varphi(w)$. It follows the prediction and forgets the first letter.

\begin{lemma}[Slides]\label{slide}
Let $w$ be admissible.
\begin{enumerate}
\item[(a)] The right slide $w'$ of $w$ is seen. If $d\le|w|-|x|$, then
\[
 C_d(w')\equiv(1+X)\,C_d(w)\pmod{X^d}.
\]
\item[(b)] There is a seen word of the same length whose right slide is $w$. It has the form $az$, where $w=zc$.
\end{enumerate}
\end{lemma}
\begin{proof}
Since $w$ is clean, (b) and the first part of (a) are Lemma~\ref{neighbours}. For the congruence write $w=az$. If $i=0$, let $z=z'c$. By \eqref{diff},
\[
 \varepsilon_0(w')=\varphi(az'c)+\varphi(z'c)=\varphi(az')+c=\varepsilon_0(w).
\]
Let $1\le i<d$. Deleting the last $i$ letters of $w'$ gives a prefix $z'c$ of $z$. Let $z'=z''c'$. By \eqref{diff} for $az''c'$,
\[
 \varepsilon_i(w)+\varepsilon_{i-1}(w)=\bigl(c'+\varphi(az'')\bigr)+\bigl(c+\varphi(az')\bigr)=c+\varphi(z')=\varepsilon_i(w').
\]
All words to which we have applied \eqref{diff} are factors of $w$ of length at least $|x|$, because $i<d\le|w|-|x|$. So they are clean.
\end{proof}

\begin{lemma}[Projection]\label{projection}
Let $1\le d\le D$, let $xv$ be seen with $|v|=d$, and suppose that $C=C_d(xv)$ has constant term $1$. For every $h$ with $0\le h<d$ there is a word $u$ of length $d-1$ such that $xu$ is seen and
\[
 X\,C_{d-1}(xu)=C+(1+X)^h .
\]
\end{lemma}
\begin{proof}
Slide $xv$ to the left $h$ times with Lemma~\ref{slide}(b). Each time a letter is added at the front and the last letter is deleted. We obtain a seen word $W=a_h\ldots a_1x v'$, where $v'$ is $v$ without its last $h$ letters. By Lemma~\ref{slide}(a)
\[
 C\equiv(1+X)^hC_d(W)\pmod{X^d}.
\]
So $C_d(W)$ has constant term $1$. Let $W^-$ be $W$ without its last letter. It contains $x$ since $h<d$, and $X\,C_{d-1}(W^-)=C_d(W)+1$. Now slide $W^-$ to the right $h$ times. This deletes $a_h,\ldots,a_1$ and gives a seen word $xu$ with $|u|=d-1$ and
\[
 X\,C_{d-1}(xu)\equiv(1+X)^h\bigl(C_d(W)+1\bigr)\equiv C+(1+X)^h\pmod{X^d}.
\]
Both sides have degree less than $d$, so they are equal.
\end{proof}

Let us call a sequence $\A_0,\ldots,\A_D$ of sets of polynomials over $\F$ a \emph{projective family} if
\begin{enumerate}
\item[(P1)] some $C\in\A_D$ has constant term $1$, and
\item[(P2)] if $1\le d\le D$, $C\in\A_d$ has constant term $1$ and $0\le h<d$, then $(C+(1+X)^h)/X\in\A_{d-1}$.
\end{enumerate}
Put $\A_d(x)=\{C_d(xv):|v|=d,\ xv\text{ is seen}\}$. This set has as many elements as $x$ has seen extensions by $d$ letters. By Lemma~\ref{projection} the family $\A_0(x),\ldots,\A_D(x)$ satisfies (P2). If moreover $|v|=D-1$ and both $xv0$ and $xv1$ are seen, it satisfies (P1), because one of the two last letters differs from $\varphi(xv)$.

\section{Coding with digits}\label{coding}
\begin{lemma}[Coding]\label{code}
Let $\varepsilon>0$. If $D$ is sufficiently large, then for every projective family $\A_0,\ldots,\A_D$ there is an $E\le D$ such that $\A_E$ has at least $2^{(1-\varepsilon)D}$ elements. Here $E$ depends only on $\varepsilon$ and $D$.
\end{lemma}

By Lemma~\ref{projection} there are up to $d$ ways to pass from $\A_d$ to $\A_{d-1}$, but different choices of the exponents $h$ can lead to the same polynomial. Lemma~\ref{code} says that suitable choices produce almost as many polynomials as there are of degree less than $D$, on a logarithmic scale. The rest of this section contains the proof. We write $Y=1+X$ and expand polynomials in powers of $Y$.

\subsection*{Every second exponent is free}
Let $C_0\in\A_D$ have constant term $1$. Let $M$ be even with $M+3\le D$, and for each odd $i<M$ let $h_i$ be given with $0\le h_i<D-i$. We claim that there are $e_i\in\{0,1,2,3\}$ for the even $i<M$ and a polynomial $C_M\in\A_{D-M}$ such that
\begin{equation}\label{rows}
 X^MC_M=C_0+\sum_{\substack{i<M\\ i\text{ even}}}X^iY^{e_i}+\sum_{\substack{i<M\\ i\text{ odd}}}X^iY^{h_i}.
\end{equation}
We apply (P2) for $i=0,\ldots,M-1$ with the exponent $e_i$ or $h_i$ and call the results $C_1,\ldots,C_M$. For this $C_i$ must have constant term $1$. Suppose that this holds for an even $i$. The constant term of $C_{i+1}=(C_i+Y^{e_i})/X$ is the coefficient of $X$ in $C_i$ plus $e_i$. The constant term of $C_{i+2}$ is the coefficient of $X^2$ in $C_i$ plus $\binom{e_i}2+h_{i+1}$. The pair $\bigl(e_i,\binom{e_i}2\bigr)$ takes all four values modulo $2$ for $e_i=0,1,2,3$. So we can choose $e_i$ such that both constant terms are $1$. This proves the claim.

Since $X^iY^{e_i}=(1+Y)^iY^{e_i}$ has degree at most $M+1$ in $Y$ for even $i<M$, the coefficients of $X^MC_M-C_0$ at $Y^r$ with $r\ge M+3$ are those of
\begin{equation}\label{odd}
 \sum_{\substack{i<M\\ i\text{ odd}}}(1+Y)^iY^{h_i}.
\end{equation}
We think of $i$ as a row and of $h_i$ as a position in that row. Each odd row contains exactly one position. We have to choose positions in $2^{(1-\varepsilon)D}$ ways that can be recovered from \eqref{odd}, and $M$ has to be small compared with $D$. We fix the set of positions and vary the rows in which they are placed.

\subsection*{The digit lemma}
Let $p\ge1$, let $s\ge2$ be a power of $2$, and put $q=2s^p$. For a subset $J$ of $\{0,\ldots,p-1\}$, which we call a \emph{mask}, let $g(J)=\sum_{i\in J}2s^i$. Since each $2s^i$ is a power of $2$, we have over $\F$
\begin{equation}\label{expand}
 (1+Y)^{g(J)}=\prod_{i\in J}\bigl(1+Y^{2s^i}\bigr)=\sum_{I\subseteq J}Y^{g(I)} .
\end{equation}
An \emph{anchor} is an integer $a=a_*+\sum_{i<p}a_i\cdot2s^i$ with $a_*\in\{0,1\}$ and $0\le a_i\le s-2$. Its \emph{height} is $|a|=\sum_ia_i$, and its \emph{colour} is $\sum_iia_i$ modulo $p$. The sum $a+g(I)$ is formed without carries, it determines $a_*$ and all $a_i+\mathbf 1_{i\in I}$, and it is less than $q$.

\begin{lemma}[Digits]\label{digits}
Let $A$ be a set of anchors of the same colour. For $a\in A$ let $J_a$ and $J'_a$ be masks. If
\[
 \sum_{a\in A}Y^a(1+Y)^{g(J_a)}\equiv\sum_{a\in A}Y^a(1+Y)^{g(J'_a)}\pmod{Y^q},
\]
then $J_a=J'_a$ for all $a\in A$.
\end{lemma}
\begin{proof}
Otherwise let $a$ be an anchor of least height with $J_a\ne J'_a$, and let $i$ belong to exactly one of $J_a$, $J'_a$. We compare the coefficients of $Y^{a+2s^i}$. By \eqref{expand} an anchor $c$ contributes the number of sets $I\subseteq J_c$ with $c+g(I)=a+2s^i$ to the left side. For such a set, addition of the digits gives $|c|+|I|=|a|+1$. The contribution of $I=\varnothing$ is the same on both sides. If $|I|\ge2$, then $|c|<|a|$, so $J_c=J'_c$. If $I=\{i'\}$, then $c$ and $a$ have the same height, and their colours differ by $i-i'$ modulo $p$. So $i'=i$ and $c=a$. This contributes $1$ on exactly one side, a contradiction.
\end{proof}

\subsection*{Permutations of the masks}
Let $\M$ be the set of all $2^p$ masks. There are $2(s-1)^p$ anchors, so some colour is shared by at least $2(s-1)^p/p$ of them. Put
\[
 P=\left\lfloor\frac{2(s-1)^p}{p\,2^p}\right\rfloor,
\]
where $s$ is so large that $P\ge1$, and choose distinct anchors $\alpha(j,J)$ of this colour for $0\le j<P$ and $J\in\M$. Let $n\ge1$. A \emph{block} is a pair $u=(\nu,\rho)$ with $0\le\nu<n$ and $\rho\in\{0,\ldots,s/2-1\}^p$. We number the $B=n(s/2)^p$ blocks in some order by $\operatorname{pos}(u)\in\{0,\ldots,B-1\}$. Let $M=qPn$.

For a block $u$, $0\le j<P$ and $J\in\M$ define the row
\[
 r(u,j,J)=\theta_u+g(J)+q(j+P\nu),\qquad\theta_u=1+\sum_{i<p}2\rho_i\cdot2s^i .
\]
The digits of $\theta_u+g(J)$ are $2\rho_i+\mathbf 1_{i\in J}$. So every odd number less than $M$ is $r(u,j,J)$ for exactly one triple $(u,j,J)$.

A \emph{code} $\sigma$ consists of a permutation $\sigma_{u,j}$ of $\M$ for each block $u$ and each $j<P$. In \eqref{rows} we give the row $r\bigl(u,j,\sigma_{u,j}(J)\bigr)$ the exponent
\[
 M+3+q\operatorname{pos}(u)+\alpha(j,J).
\]
For every code this assigns one exponent to each odd row. The condition $h_i<D-i$ is satisfied if
\begin{equation}\label{room}
 2M+3+qB\le D .
\end{equation}
Let $C_\sigma\in\A_{D-M}$ be the resulting polynomial. We claim that different codes give different polynomials.

Suppose that $C_\sigma=C_{\sigma'}$ and $\sigma\ne\sigma'$. Let $u$ be the block with least $\operatorname{pos}(u)$ on which the codes differ. In degrees at least $M+3$ the two sums \eqref{odd} agree. They are sums over the blocks of $Y^{M+3+q\operatorname{pos}(u)}R_u$, where
\[
 R_u=\sum_{j<P}\sum_{J\in\M}(1+Y)^{r(u,j,\sigma_{u,j}(J))}\,Y^{\alpha(j,J)}.
\]
The blocks before $u$ contribute equally, and those after $u$ do not affect degrees less than $M+3+q(\operatorname{pos}(u)+1)$. Hence $R_u$ is the same modulo $Y^q$ for both codes. Since $(1+Y)^q=1+Y^q\equiv1$ modulo $Y^q$,
\[
 R_u\equiv(1+Y)^{\theta_u}\sum_{j<P}\sum_{J\in\M}Y^{\alpha(j,J)}(1+Y)^{g(\sigma_{u,j}(J))}\pmod{Y^q}.
\]
The factor $(1+Y)^{\theta_u}$ is invertible modulo $Y^q$. By Lemma~\ref{digits} we have $\sigma_{u,j}=\sigma'_{u,j}$ for all $j$, a contradiction.

\subsection*{Counting}
Among the numbers up to $2^p$ there are $2^i$ in the interval $(2^i,2^{i+1}]$ for each $i<p$. So $(2^p)!\ge\prod_{i<p}2^{i2^i}\ge2^{(p-2)2^p}$. With $E=D-M$ we obtain
\[
 |\A_E|\ge\bigl((2^p)!\bigr)^{PB}\ge2^T,\qquad T=(p-2)\,2^pP\,B .
\]
For fixed $p$ and $s$ let $n$ be the greatest integer that satisfies \eqref{room}. As $2M+qB=qn\bigl(2P+(s/2)^p\bigr)$, we have for $D\to\infty$
\[
 \frac TD\longrightarrow\frac{(p-2)\,2^pP\,(s/2)^p}{2s^p\bigl(2P+(s/2)^p\bigr)}=\frac{(p-2)P}{2\bigl(2P+(s/2)^p\bigr)} .
\]
As $s\to\infty$ with $p$ fixed, $P/(s/2)^p\to2/p$, and the right side tends to $(1-\frac2p)/(1+\frac4p)$. So we can choose first $p$ and then $s$ such that the limit exceeds $1-\varepsilon$. This proves Lemma~\ref{code}. \qed

\section{Few words have many extensions}\label{tree}
A word $w$ is \emph{branching} at time $N$ if both $w0$ and $w1$ are seen. The lemmas of this section hold for every binary sequence.

\begin{lemma}[Branching words]\label{branch}
\begin{enumerate}
\item[(a)] Let $t\ge1$ and $L(t+1)\le k\le L(t)$. Then $w_k(t)$ is branching at time $t+1$ and not at time $t$.
\item[(b)] At most $N$ words are branching at time $N$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $t<N$. A word $w$ is branching at time $t+1$ and not at time $t$ exactly if it is a window at $t$, one of its followers has been seen before and $wb_t$ is new. For $w=w_k(t)$ and $t\ge1$ this means that $k\le L(t)$ and $L(t+1)\le k$. This proves (a). By \eqref{up} the number of such $k$ is $L(t)-L(t+1)+1$. The sum over $t<N$ is $N-L(N)\le N$.
\end{proof}

\begin{lemma}[Extensions]\label{extensions}
Let $U$ be a set of words and let $E,T\ge0$. If for each $x\in U$ there are at least $2^T$ words $v$ of length $E$ such that $xv$ is seen, then
\[
 |U|\,(2^T-1)\le EN .
\]
\end{lemma}
\begin{proof}
Let $Q_i$ be the number of seen words of the form $xv$ with $x\in U$ and $|v|=i$. A seen word has at most one seen extension by one letter unless it is branching, and then it has two. By Lemma~\ref{branch}(b) $Q_{i+1}\le Q_i+N$. For fixed $E$ the word $xv$ determines $x$ and $v$. Hence $2^T|U|\le Q_E\le|U|+EN$.
\end{proof}

\section{Proof of the criterion}\label{conclusion}
\subsection*{Labels}
For $t\ge1$ let $\ell(t)=w_{L(t)}(t)$ be the longest old window at time $t$. If $t$ is not an ascent, then by Lemma~\ref{branch}(a) the word $\ell(t)$ becomes branching exactly at time $t+1$. So the labels $\ell(t)$ at different times that are not ascents are different.

Fix $D\ge1$. Let $S_N$ be the set of all $t$ with $1\le t<N$ that are not ascents, satisfy $L(t)\ge D+m$, and for which the word $x(t)$ in the factorization
\[
 \ell(t)=x(t)\,v(t),\qquad |v(t)|=D-1,
\]
is regular.

\begin{lemma}\label{selected}
For fixed $D$ we have $N-|S_N|=o(N)$.
\end{lemma}
\begin{proof}
The time $0$ and the ascents account for $1+\asc(N)=o(N)$ exceptions, and boundedly many times have $L(t)<D+m$. For all other $t<N$ outside $S_N$ the word $x=x(t)$ is not regular. So there is a seen word $w$ that contains $x$ with $|w|\le|x|+D$, and a factor $y$ of $w$ with $|y|\ge|x|$ that is not clean. Both $x$ and $y$ arise from $w$ by deleting at most $D$ letters. So $x$ arises from $y$ if we add at most $D$ letters at each end and then delete at most $D$ letters at each end. Therefore each $y$ leads to a number of words $x$, and of labels $xv(t)$, that is bounded in terms of $D$. Since $|y|\le K(N)+D$, Lemma~\ref{unclean} shows that there are $o(N)$ words $y$. The labels are different, so there are $o(N)$ such times.
\end{proof}

\begin{lemma}[Upper frequencies]\label{cap}
Let $\varepsilon>0$. For all sufficiently large $n$ and every word $v$ of length $n$,
\[
 \limsup_{N\to\infty}\frac1N\#\{i<N:\ v\text{ occurs at position }i\}\le2^{-(1-\varepsilon)n}.
\]
\end{lemma}
\begin{proof}
Let $D=n+1$ and let $E\le D$ be as in Lemma~\ref{code} for $\varepsilon/2$. Let $T$ be the integer part of $(1-\varepsilon/2)D$. Let $U$ be the set of words $x(t)$ with $t\in S_N$ and $v(t)=v$. For $x\in U$ the word $xv$ is a label, so it is branching at time $N$. As we saw at the end of \ssec{slides}, $\A_0(x),\ldots,\A_D(x)$ is a projective family. So $x$ has at least $2^T$ seen extensions by $E$ letters, and Lemma~\ref{extensions} gives $|U|\le EN/(2^T-1)$. The word $xv$ determines $t$. So there are at most this many $t\in S_N$ with $v(t)=v$.

If $v$ occurs at position $i$, it is the window at time $i+D-1$. So $v$ occurs at no more than $|U|+(N-|S_N|)+D$ positions $i<N$. By Lemma~\ref{selected} the upper limit in question is at most $D/(2^T-1)$. This is less than $2^{-(1-\varepsilon)(D-1)}$ if $D$ is large.
\end{proof}

\subsection*{From upper frequencies to normality}
The following lemma is a case of a criterion of Piatetski-Shapiro \cite{PS1,PS2}, whose strong form allows a factor $2^{o(n)}$. See \cite[Theorem~3]{KoS}. We include a proof.

\begin{lemma}\label{ps}
If the conclusion of Lemma~\ref{cap} holds for every $\varepsilon>0$, then $b$ is normal.
\end{lemma}
\begin{proof}
Let $u$ be a word of length $\ell\ge1$ and let $0<\delta\le1$. Cut a word $y$ of length $n=r\ell$ into $r$ consecutive pieces of length $\ell$ and let $f(y)$ be the proportion of pieces equal to $u$. For a uniformly random $y$ the pieces are independent. By Hoeffding's inequality \cite{Ho} at most $2\cdot2^ne^{-2\delta^2r}$ words $y$ satisfy $|f(y)-2^{-\ell}|>\delta$. Call these words bad. Choose $\varepsilon>0$ with $\varepsilon\ell\log2\le\delta^2$. If $r$ is large and $N$ is large in terms of $r$, each word of length $n$ occurs at no more than $2\cdot2^{-(1-\varepsilon)n}N$ positions $i<N$. So for at most
\[
 4\cdot2^{\varepsilon r\ell}e^{-2\delta^2r}N\le4e^{-\delta^2r}N\le\delta N
\]
positions $i<N$ the word $y_i=b_i\ldots b_{i+n-1}$ is bad. Hence the average of $f(y_i)$ over $i<N$ differs from $2^{-\ell}$ by at most $2\delta$.

On the other hand, this average is the mean over $0\le j<r$ of the proportion of $i<N$ such that $u$ occurs at $i+j\ell$. Each of these proportions differs by at most $2n/N$ from the proportion of $i<N$ such that $u$ occurs at $i$. For large $N$ the latter is therefore within $3\delta$ of $2^{-\ell}$.
\end{proof}

Theorem~\ref{main} follows from Lemmas~\ref{cap} and~\ref{ps}. One can also deduce it from Lemma~\ref{cap} with entropy. Every limit of the word frequencies along a subsequence is a shift-invariant measure, by the lemma its entropy is maximal, and the uniform measure is the only such measure.

\section{Free choices}\label{choices}
In this section we prove Theorem~\ref{many}. We call a time $t$ \emph{free} for a sequence in $\mathcal F$ if $t=0$ or $t$ is an ascent.

\begin{lemma}\label{free}
Let $b\in\mathcal F$.
\begin{enumerate}
\item[(a)] If $b'\in\mathcal F$ agrees with $b$ before time $t$ and $b'_t\ne b_t$, then $t$ is free for both sequences.
\item[(b)] If $t$ is free for $b$, then no suffix of $b_0\ldots b_{t-1}$ has exactly one precedent.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Suppose that $t\ge1$ is not an ascent for $b$, and let $w=\ell(t)$ be the longest old window. Then $wb_t$ is new, so $b_t$ differs from every letter that has followed $w$ before. Thus all these letters are equal, and by the first-two property $w$ has occurred only once before. Now the first-two property at $w$ determines the next letter in both sequences, a contradiction. The roles of $b$ and $b'$ can be exchanged.

(b) This is clear for $t=0$. Let $t$ be an ascent. Then $\ell(t)$ has an earlier occurrence, at a time $i$ say, that is followed by $b_t$. If a suffix $v$ has exactly one precedent $e$, then it is a suffix of $\ell(t)$, so it occurs at time $i$ and $e=i$. Hence $b_e=b_t$, which contradicts the first-two property at $v$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{many}]
(i) Since $L(t)\to\infty$, every $b\in\mathcal F$ has infinitely many ascents. Let $b^{(0)},b^{(1)},\ldots$ be sequences. Consider the following rule for a word $u$ of length $t$. If some suffix has exactly one precedent $e$, append the opposite of $u_e$. All such suffixes have the same precedent, because one of them is a suffix of the other. Otherwise append the opposite of $b^{(n)}_t$, where $n$ is the number of free times before $t$. This rule is contrary. The proof of Theorem~\ref{rules} shows that from the empty seed it generates a sequence in $\mathcal F$. By Lemma~\ref{free}(b) this sequence differs from $b^{(n)}$ at its free time with index $n$, for every $n$. So no countable list exhausts $\mathcal F$.

(ii) Suppose that two sequences in $\mathcal F$ have different prefixes of length $N$, and let $t<N$ be the first time at which they differ. By Lemma~\ref{free}(a) it is free for both sequences. Whether a time before $t$ is free depends only on the letters before $t$. So $t$ has the same index among the free times of both sequences. Therefore a prefix of length $N$ is determined by the letters at the free times before $N$. By \eqref{asclog} there are $O(N/\log N)$ such times, with an absolute constant.

(iii) Let $b$ be the sequence \oeis{A334941}. It belongs to $\mathcal F$ by Corollary~\ref{three} and the proof of Theorem~\ref{rules}. We show that $b_t=0$ at every free time $t$. This is clear for $t=0$. At an ascent $t$ the word $w=\ell(t)$ has occurred at least twice before, once followed by $b_t$ and, by the first-two property, also followed by the other letter. So for each suffix $v$ of $w$ both $v0$ and $v1$ have occurred. A longer suffix has no precedent, so with either letter it gives a new word. Hence there is a tie and the rule appends $0$. If $b'\in\mathcal F$ first differs from $b$ at time $t$, then $t$ is free for $b$ and $b'_t=1>b_t$.
\end{proof}

\section{Questions}\label{questions}
\emph{Bounded drops.} Sutner's conjecture that $L(t')\ge L(t)-2$ for $t'\ge t$ in the Ehrenfeucht--Mycielski sequence remains open. Does it hold for all sequences in $\mathcal F$? In the first $64\,000$ terms we found no larger drop for the three sequences in \ssec{intro} and for two sequences with pseudorandom letters at the free times. The program for this section is included with the formalization.

\emph{Rates.} The proof gives only a slow rate of convergence, because the constants in Lemma~\ref{selected} grow quickly with $D$. What is the true order of the discrepancy? In the experiment above there were between $108$ and $131$ ascents, far fewer than \eqref{asclog} allows. Is $\asc(N)$ bounded by a power of $\log N$?

\emph{Three occurrences.} The number two seems to be essential. Suppose that we only forbid that the first three occurrences of a word are all followed by the same letter, and append $1$ whenever this is allowed. Among the first $50\,000$ letters of the resulting sequence $73.5\%$ are ones, and the proportion changes little from $4000$ letters on. Can one prove that this sequence is not normal? The rule that appends $1$ whenever the first-two property allows it generates a normal sequence, by Theorem~\ref{rules}.

\emph{Larger alphabets.} What is the right condition for more than two letters? The identity \eqref{diff} uses that there are two.

\Needspace{8\baselineskip}
\section*{Formal verification}\label{formal}
The Lean formalization \cite{formal} proves Theorems~\ref{main}--\ref{many} and Corollary~\ref{three}. It uses Lean 4 and Mathlib and has no further hypotheses. The statements were formulated separately from the proofs in a file that imports only Mathlib. Lean's kernel evaluates the definitions of the three rules and confirms the first $16$ letters of each sequence. The proofs in Lean follow this paper lemma by lemma. Lean's kernel and the independent kernels \texttt{con-ron} and NanoDa accepted the complete proof, including everything it uses from Mathlib, and the tool Comparator confirmed that the results match the separate statements.

\begin{center}
\smallskip\footnotesize
\begin{tabular}{@{}ll@{}}
\toprule
Paper & Lean\\
\midrule
Theorem~\ref{main} & \texttt{normal\_of\_first\_two}\\
Theorem~\ref{rules} & \texttt{normal\_of\_contrary}\\
Corollary~\ref{three}, rule 1 & \texttt{ehrenfeucht\_mycielski\_contrary}, \texttt{\dots\_normal}, \texttt{\dots\_balanced}\\
Corollary~\ref{three}, rules 2, 3 & \texttt{greedy\_contrary}, \texttt{greedy\_normal}, \texttt{short\_contrary}, \texttt{short\_normal}\\
Theorem~\ref{many}(i), (ii) & \texttt{first\_two\_uncountable}, \texttt{first\_two\_prefix\_count}\\
Theorem~\ref{many}(iii) & \texttt{short\_least}\\
\midrule
Lemmas~\ref{closed}, \ref{growth}, \ref{ascents} & \texttt{closed}, \texttt{K\_square}, \texttt{count\_bound}\\
Lemma~\ref{unclean} & \texttt{clean\_of}, \texttt{card\_flawed}\\
Lemmas~\ref{neighbours}, \ref{identity} & \texttt{Clean.next}, \texttt{Clean.previous}, \texttt{pascal}\\
Lemmas~\ref{slide}, \ref{projection} & \texttt{shift\_code}, \texttt{project}\\
Lemmas~\ref{code}, \ref{digits} & \texttt{inflation}, \texttt{masks\_inj}\\
Lemmas~\ref{branch}, \ref{extensions} & \texttt{branch\_at}, \texttt{branch\_card}, \texttt{core\_bound}\\
Lemmas~\ref{selected}, \ref{cap}, \ref{ps} & \texttt{sparse\_selected}, \texttt{capped}, \texttt{normal\_of\_capped}\\
Lemma~\ref{free} & \texttt{free\_of\_ne}, \texttt{follow\_free}\\
\bottomrule
\end{tabular}
\smallskip
\end{center}

There are three differences in detail. Lean chooses $p$ and $s$ explicitly in the proof of Lemma~\ref{code}. It proves the exponential bound in Lemma~\ref{ps} directly, with $e^{-\delta^2r/8}$ in place of $e^{-2\delta^2r}$. In (C3) it uses the equivalent condition $L(j)\le k$ at the time $j$ of the second occurrence. The remarks on entropy, on \cite[Proposition~3.1]{KS}, on the rule of \cite{KX} and in \ssec{questions} are not formalized.

\section*{Acknowledgements}
The proof grew out of two Lean proofs \cite{src1,src2} that the author contributed to \href{https://lefttosolve.com}{Left to Solve} on 14 December 2026. The formal statements used there are by \texttt{jarrettbranch}, after a \href{https://mathoverflow.net/questions/479710}{question of Dominic van der Zypen}, and by Sudharsan Rajendiran. The proof for \oeis{A330731} drew on a reduction by \texttt{jh005479-sudo}. The sequences \oeis{A330731} and \oeis{A334941} are due to Aresh Pourkavoos and R\'emy Sigrist. The formalization uses Lean and Mathlib.

\subsection*{Use of AI}
The author selected the problems, directed the research and oversaw the work. OpenAI's ChatGPT (model \texttt{gpt-6.3-astra}) found the original proof for sequences with the first-two property at all words and wrote it in Lean, together with the applications to the Ehrenfeucht--Mycielski sequence and \oeis{A330731}. Anthropic's Claude extended the criterion to finitely many exceptional words, introduced contrary rules, found the application to \oeis{A334941}, proved Theorem~\ref{many}, simplified the proofs of Lemmas~\ref{code} and~\ref{branch}, reorganized the formalization and wrote this manuscript. Parts (i) and (ii) of Theorem~\ref{many} were also derived independently in another AI session of this project. The manuscript has not undergone independent human review.

\end{document}